\documentclass[11pt]{article}

\pdftrailerid{} 
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{xcolor,graphicx}
\usepackage[font=small,labelfont=bf,justification=raggedright,singlelinecheck=false,skip=6pt]{caption}
\usepackage{fancyhdr}
\definecolor{inkteal}{HTML}{175651}
\usepackage[colorlinks,linkcolor=inkteal,citecolor=inkteal,urlcolor=inkteal]{hyperref}
\hypersetup{pdftitle={Measured and coherent references at an exact quantum support boundary},pdfauthor={Mark Gladden \textendash{} Astra 6.2},pdfsubject={Time-translation covariance, correlated catalysis and programmable channels}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\supp}{supp}\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\newcommand{\ket}[1]{|#1\rangle}\newcommand{\br}[1]{\langle #1|}
\newcommand{\op}{_{\mathrm{op}}}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathcal E}\newcommand{\U}{\mathcal U}
\newcommand{\A}{\mathcal A}\newcommand{\Lk}{\mathcal L}
\newcommand{\st}{\mathrm{Stab}}
\newcommand{\norm}[1]{\lVert#1\rVert}\newcommand{\sq}{\sqrt3}
\numberwithin{equation}{section}
\title{Measured and coherent references\\at an exact quantum support boundary}
\author{Mark Gladden -- Astra 6.2\\\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
A finite phase reference can be measured before processing a quantum source or coupled to it coherently. For a four-level mixed source and a line of targets indexed by \(q\), we prove a sharp ceiling \(q\le2/5\) for globally time-covariant measure-and-operate processors, even with a consumable independent finite reference of arbitrary spectrum. Five program levels and eight measurement outcomes attain the ceiling. A coherently accessed, exactly returned 48-dimensional catalyst attains \(q=1/2\) with final correlations allowed. We characterize the closure of measured-reference outputs when the support constraint is enforced before taking the limit. For a second mixed pair, an energy-weighted support-angle inequality excludes every finite source block from producing one exact target marginal with a finite support-nonexpanding helper. All unweighted support-angle comparisons for one target nonetheless pass, and neither compression has a common complex zero. We also bound exact marginal production and finite-memory error. The coherent optimum remains open.
\end{abstract}

\section{An exact boundary question}
Consider a four-level clock with energies \(0,2,1,3\), in that order. A mixed target \(\sigma\) occupies a plane. Adding a positive amount of the ground state opens one additional direction, but still leaves a forbidden direction of exactly zero probability. Write \(g=\ket0\br0\) and \(\eta_q=q\sigma+(1-q)g\). How much of \(\sigma\) can one retain after converting a second mixed plane \(\rho\)? Figure~\ref{f:access} compares three ways of accessing a reference.
\begin{figure}[!ht]
\centering\includegraphics[width=\linewidth]{figures/reference-access.pdf}
\caption{Exact reachability of \(\eta_q=q\sigma+(1-q)g\) from one source. Filled dots and solid segments are attained; dotted segments and crosses are excluded. The five-level measured reference attains its ceiling, \(2/5\). The 48-dimensional returned catalyst attains \(1/2\); the dashed interval \(1/2<q<1\) is unresolved. The endpoint \(q=1\) is excluded independently by parity.}\label{f:access}
\end{figure}

The separation does not require the measured reference to be returned, a bound on its energy, or a bound on phase-estimation error. It exploits an \emph{exact zero}. Positive leakage, however small, removes the argument imposing the measured-reference ceiling.

Throughout, energies are in fixed units, \(U_X(t)=e^{-itH_X}\), and \(\U^X_t(A)=U_X(t)AU_X(t)^*\). Covariance means intertwining these conjugations for every real time, on all input operators. All systems have finite dimension. Generators add on tensor products. For a density \(x\), \(P_x\) denotes its support projector and \(D(x,y)=\norm{x-y}_1/2\). An exactly returned catalyst \(C\) starts independent of the source in a state \(\tau\); its \emph{whole} final marginal must equal \(\tau\), with unrestricted final correlations. Multiple exact output marginals do not mean a product output.

\paragraph{Relation to previous results.}
Gladden~\cite[Thm.~1]{parent} characterizes the closure of correlated-catalytic conversion for compact Lie symmetries and gives exact attainability for allowed full-rank targets. For the identity component \(G^\circ\), the residual state symmetry of the source must stabilize the target. Neither the classification nor its full-rank achievability construction is a result of this paper. The state-stabilizer necessity also appears in Lai and Zhang~\cite[Thm.~1]{lai}. Their supplementary Proposition~S6 (Sec.~S5) establishes the separate requirement
\(\st_{G^\circ}(P_\rho)\subseteq\st_{G^\circ}(P_\sigma)\).
In particular their proposition is the support-stabilizer test itself, not just a related state criterion. When the source support is invariant and the symmetry group is connected, their necessity and the full-rank result of~\cite{parent} settle the exact question: the target support must be invariant and the residual state symmetry must hold. For sufficiency restrict the target representation to its invariant support, apply the full-rank result there, then embed. For disconnected compact Lie \(G\) the same conclusion uses \(G^\circ\)-invariance of both supports, not full \(G\)-invariance: first construct the protocol on \(G^\circ\) and lift it by the finite-component construction of~\cite[App.~B]{parent}. For the time-translation examples below the group is the circle; the two planes have trivial stabilizers in that circle and noninvariant supports.

The measured-reference architecture already appears in Gschwendtner, Bluhm and Winter~\cite[Def.~17]{gbw}. Phase estimation followed by a conditional operation and approximate gate programming also have a substantial literature~\cite{yang,ng}. The result here identifies the effective Kraus space when exact support must be preserved and computes an attained optimum on a particular target line. In the coherent direction the cycle converting equal marginals into a catalyst is the known construction of~\cite[Prop.~S.23]{st}. The nontrivial input to it here is a certified three-copy channel with the prescribed marginal.

Sections~\ref{s:measure}--\ref{s:coh} establish the operational separation. Section~\ref{s:weight} develops the unrestricted weighted-support obstruction and gives a zero-free counterexample to the sufficiency of simpler tests. Sections~\ref{s:memory} and~\ref{s:degree} explain what can be bounded when rank opens or when the output quantity is its number of exact marginals. Appendix~\ref{a:refiner} treats a two-input refinement strategy and its limit. Appendix~\ref{a:controls} gives the retuning argument, an explicit leaking sequence and an entanglement-breaking contrast. The files for the finite constructions are identified on p.~\pageref{data:certs}.

\section{What a measured program can implement}\label{s:measure}
Fix input and output generators with integer charges (after choices of origin and a common energy unit), source support \(R=\supp\rho\), and an output subspace \(T\). A measured processor on a source and program \(P\) has the form
\begin{equation}\label{eq:mo}
\Lambda(A\otimes B)=\sum_x\E_x(A)\Tr(M_xB).
\end{equation}
Here \(M\) is a POVM, each \(\E_x\) is CPTP, and the full \(\Lambda\) is covariant. Continuous outcome integrals are allowed. The individual \(\E_x\) need not be covariant or entanglement breaking. The program starts in an arbitrary finite-dimensional state \(\kappa\), with arbitrary real finite energies. There is no return condition. Coherent program coupling, source feedback and source-dependent postselection are outside \eqref{eq:mo}.

For each energy difference let
\[
\Lk_\Delta=\{K:H_oK-KH_i=\Delta K,\ KR\subseteq T\},
\qquad \Lk=\bigoplus_\Delta\Lk_\Delta .
\]
A channel with Kraus operators in \(\Lk\) need \emph{not} be covariant: coherences between different \(\Delta\) are permitted within one Kraus operator.

\begin{theorem}[Closure with support enforced before the limit]\label{th:mo}
The trace-norm closure of the outputs \(\Lambda(\rho\otimes\kappa)\) of finite measured processors for which \(\supp\Lambda(\rho\otimes\kappa)\subseteq T\) is precisely
\[
\{\E(\rho):\ \E\text{ CPTP with Kraus operators in }\Lk\}.
\]
In the approximating sequence the output lies in \(T\) at every finite size; no support condition is imposed on intermediate circuit states. Without taking closure the inclusion into the displayed set still holds.
\end{theorem}
\begin{proof}
The closure of the joint one-parameter representation on input, output and program is a compact connected torus \(G\). Covariance extends there by continuity. Twirl \eqref{eq:mo} over this group. Its output on the product input becomes an average of \(\E_{x,a}(\rho)\), the input/output conjugates of \(\E_x\), with weights \(p_x(a)=\Tr(\kappa U_P(a)M_x U_P(a)^*)\). These are nonnegative real-analytic functions. An active weight (one not identically zero) is positive on a dense subset. The integral over outcomes and group elements of the nonnegative leakage \(p_x(a)\Tr(P_{T^\perp}\E_{x,a}(\rho))\) is zero. Its group integral thus vanishes for every active discrete outcome, or almost every active outcome in the continuous case. Thus \(\E_{x,a}(\rho)\) has no leakage for every \(a\), by continuity. For continuous outcomes take the finite scalar measure \(\Tr M(dx)\), use its positive matrix density, and apply Fubini before the continuity argument. Inactive outcomes have zero probability also at the identity.

For a Kraus operator \(K\) of an active branch, faithfulness of \(\rho\) on \(R\) gives \(P_{T^\perp}U_o(t)KU_i(t)^*P_R=0\) for every \(t\). Indeed the branch leakage is a sum of squares of Hilbert--Schmidt norms. The Fourier components are distinct, hence each \(K_\Delta R\subseteq T\). At the identity the effective source channel is a mixture of such branches, proving necessity. A positive Choi matrix supported in \(\mathrm{vec}(\Lk)\) characterizes this Kraus condition. Together with trace preservation it defines a compact set, so its output set is closed.

Conversely let \(\E\) have the indicated Kraus operators and let \(u_L=L^{-1/2}\sum_{k=0}^{L-1}\ket k\), \(H_P\ket k=k\ket k\). Use the phase POVM \(L\ket{u_L(t)}\br{u_L(t)}\,dt/(2\pi)\), where \(u_L(t)=U_P(t)u_L\), with conjugate channel \(\E_t=\U_t^o\E\U_{-t}^i\). Their joint average is covariant. Each conjugated Kraus operator is a phase-weighted sum of support-compatible components, so the output never leaves \(T\). The Fourier coefficients of the outcome density on \(u_L\) are \(h_d^{(L)}=(1-|d|/L)_+\), by counting ordered program-level pairs of difference \(d\). A source Kraus cross term of frequency difference \(d\) is multiplied by \(h_d^{(L)}\), tending to one for every one of the finitely many terms. If desired, more than \(L-1+\max_{\Delta,\Delta'}|\Delta-\Delta'|\) equally spaced phases give the identical joint channel by exact quadrature.
\end{proof}

\section{An exact ceiling and a five-level program}\label{s:ceiling}
Our four-level instance, in energy order \(H=\diag(0,2,1,3)\), is
\begin{equation}\label{eq:rw}
R_0=\begin{pmatrix}2&0\\0&2\\1/2&-\sq/2\\\sq/2&1/2\end{pmatrix},
\quad W=\begin{pmatrix}1&0\\0&1\\\sq/2&-1/2\\1/2&\sq/2\end{pmatrix},
\quad \rho=R_0R_0^*/10,\quad \sigma=WW^*/4 .
\end{equation}
Here \(R_0^*R_0=5I,\ W^*W=2I\), so the two nonzero eigenvalues of each density are \(1/2,1/2\). For \(0<q<1\), \(\eta_q\) has support \(T=\ker w\), \(w=(0,2,1,-\sq)\): \(wW=w\ket0=0\) and \(\ket0\notin\ran W\). The endpoints have smaller support contained in \(T\).
\begin{theorem}\label{th:ceiling}
For \eqref{eq:rw}, a finite measured reference produces \(\eta_q\) exactly if and only if \(0\le q\le2/5\). Every output \(\omega\) of this class supported in \(T\) satisfies \(3\omega_{00}+7\omega_{11}\ge14/5\).
\end{theorem}
\begin{proof}
Writing \(E_{ab}=\ket a\br b\), a basis for \(\Lk\), with its shifts, is
\begin{equation}\label{eq:six}
\begin{array}{c|rrrrrr}
i&0&1&2&3&4&5\\\hline
B_i&E_{00}&E_{01}&E_{02}&E_{03}&D_0&F\\
\Delta_i&0&-2&-1&-3&0&1
\end{array}
\end{equation}
where \(D_0=\diag(0,\sq/2,3,1)\), \(F=-2E_{12}+E_{20}+E_{31}\).
To obtain the table, put an unknown at each position with \(H_a-H_b=\Delta\) and apply \(wKR_0=0\). At shifts \(-3,-2,-1\) the only free row is the ground row. At zero the diagonal entries obey \(d_2=3d_3,\ d_1=\sq d_3/2\); the ground entry is free. At \(+1\) the three entries in positions \(12,20,31\) are in the ratio \(-2:1:1\); the remaining positive shifts have zero kernel. These linear equations are over \(\C\).

By Theorem~\ref{th:mo}, an attainable output in \(T\) has form \(\omega=\sum X_{ij}B_i\rho B_j^*\), with \(X\succeq0\) complex and \(F_X=\sum X_{ij}B_j^*B_i=I\). Set
\[
Y=\begin{pmatrix}
-6&0&-3/2&-3\sq/2\\
0&-6&3\sq/2&-3/2\\
-3/2&3\sq/2&-1/2&0\\
-3\sq/2&-3/2&0&-3/2
\end{pmatrix},\qquad Z=\diag(15,35,0,0).
\]
Multiplication of \eqref{eq:six} gives the six-by-six coefficient identity
\(\big[\Tr(YB_j^*B_i)+\Tr(ZB_i\rho B_j^*)\big]_{ij}=\diag(0,0,1,0,0,0)\).
Thus \(\Tr Y+\Tr Z\omega=X_{22}\ge0\). Since \(\Tr Y=-14\), this proves the population witness. On \(\eta_q\) one finds \(\Tr Y+\Tr(Z\eta_q)=1-5q/2\), so nonnegativity gives \(q\le2/5\).

For attainment define a seed channel using the same formula with real Gram matrix \(G\) given by
\begin{gather*}
(G_{00},G_{11},G_{22},G_{33},G_{44},G_{55})=(3/4,3/4,0,1,0,1/4),\\
G_{05}=G_{50}=5\sq/32,\qquad G_{15}=G_{51}=5/16 ,
\end{gather*}
with unlisted entries zero. The block on \((0,1,5)\) has elimination pivots \(3/4,3/4,17/768\), and index \(3\) contributes a positive singleton. Thus \(G\) is positive of rank four. Its full effect is \(I\), since the \(05,15\) products in the effect vanish and the diagonals sum to \(I\). Use \(u_5\) and \(t_x=2\pi x/8\), \(0\le x<8\), with \(M_x=(5/8)\ket{u_5(t_x)}\br{u_5(t_x)}\) and the conjugated seed channels. The outcomes resolve the identity, and no nonzero harmonic aliases to zero in the joint channel: the program contributes at most four and the nonzero seed cross terms at most three. Thus the discrete joint channel equals the covariant Haar average on all joint inputs. Its effective Gram on \(u_5\) retains the diagonal, with \(X_{05}=\sq/8,\ X_{15}=1/8\) by the factors \(h_1^{(5)}=4/5,\ h_3^{(5)}=2/5\). Substitution gives
\[
\omega=\frac1{20}\begin{pmatrix}
14&0&\sq&1\\0&2&-1&\sq\\ \sq&-1&2&0\\1&\sq&0&2
\end{pmatrix}=\eta_{2/5}.
\]
The covariant erasure channel \(\mathcal D_s(A)=sA+(1-s)\Tr(A)g\) with \(s=5q/2\) attains all smaller parameters.
\end{proof}
Two qualifications are useful. First, the usual unconstrained estimate of \(\sigma\) can be arbitrarily accurate. Take any unitary carrying the plane of \(\rho\) to that of \(\sigma\), and use the phase program of Theorem~\ref{th:mo} with this seed but no constraint on \(T\). Each effective Fourier coefficient converges to its seed value. In contrast, if the support is constrained to \(T\), the observable \(Z/5\) has spectral range seven and separates \(\eta_q\) from all measured outputs there by
\[
D(\omega,\eta_q)\ge(q-2/5)/14\quad(q>2/5).
\]
The bound is \(1/140\) at \(q=1/2\). Second, measuring the program is not the same as measuring the source. For the effective saturating source channel the unnormalized Choi matrix (output first) has input-partial-transpose principal minor \(-1/64\) on zero-based indices \(0,9\). Hence it is not entanglement breaking; see Appendix~\ref{a:controls} for the contrasting support restriction on entanglement-breaking channels.

\begin{prop}[No covariant success branch without a reference]\label{pr:herald}
There is no covariant CP map \(\Psi\) with \(\Psi(\rho)=\lambda\eta_q\) for \(\lambda>0,\ q>0\), \(q\le1\).
\end{prop}
\begin{proof}
Diagonalizing the positive Choi operator in its energy-difference blocks gives definite-frequency Kraus operators. Positivity on \(\ran R_0\) forces each operator into its own sector in \eqref{eq:six}. Let \(a_l E_{00}+b_lD_0\) be the zero-shift operators and \(c_l F\) the shift-one operators. Write \(C=\sum|b_l|^2,\ f=\sum|c_l|^2,\ B=\sum a_l\overline b_l\). Multiplication gives output populations \(3C/10+2f/5\) and \(9C/10+2f/5\) at positions 1 and 2. They must agree, so \(C=B=0\). But the \(03\) coherence is \(\sq B/10\), whereas the required value is \(\lambda q/8\). This needs no trace-preservation assumption.
\end{proof}

\section{A coherent cycle that crosses the ceiling}\label{s:coh}
\begin{theorem}\label{th:cycle}
A covariant channel converts one \(\rho\) of \eqref{eq:rw} to \(\eta_{1/2}\) with an initially independent, exactly returned catalyst of dimension 48. A catalyst of dimension eight suffices for \(\eta_{2/5}\). Each construction attains every smaller \(q\) by output erasure.
\end{theorem}
These are computer-assisted \emph{finite} constructions. We specify the algebraic meaning of the data and the full acceptance test, including why the tested coordinates suffice. In particular a tiny positive eigenvalue is never discarded to obtain a support equality.

\begin{proof}
Use the product basis in lexicographic order \(0,1,2,3\), and write \(H^{(s)}\) for the sum on \(s\) slots. The three-copy certificate gives 327 matrices \(K_j:\C^{64}\to\C^{64}\) with specified energy shifts \(\Delta_j\). In storage \(K_j=B\widehat K_j\), where the 20 columns of \(B\) are the \emph{unnormalized} permutation-orbit sums of triples. The entries of \(\widehat K_j\) are stored as \((a+b\sq)/d_j\) with integers \(a,b,d_j,\ d_j>0\). For each matrix the exact tests are
\[
H^{(3)}K_j-K_jH^{(3)}=\Delta_j K_j,\qquad
(w\otimes I_{16})K_jR_0^{\otimes3}=0.
\]
The first makes \(K_j^*K_j\) energy block diagonal. The second, with the symmetric output range, places all three output supports in \(T\) on the occupied input. Real coefficients allow us to use only the upper triangles of the equal-energy blocks of \(K_j^*K_j\). There are 322 entries: the energy-block sizes are the coefficients of \((1+x+x^2+x^3)^3\), and a block of size \(d\) contributes \(d(d+1)/2\).

Make each column \(M_{:j}\) out of these 322 entries and the five coordinates \(01,02,11,12,22\) of the first marginal of \(K_j\rho^{\otimes3}K_j^*\). Set the first entries of \(b\) to the corresponding entries of \(I_{64}\), and its last five to \((0,\sq/16,1/8,-1/16,1/8)\). The weights are defined by the \emph{exact} equation \(M\alpha=b\) over \(\mathbb Q(\sq)\). No floating solution defines this channel. The dataset supplies a dyadic matrix \(D\) and vector \(v\) with denominator \(2^{50}\). The integer acceptance checks give
\begin{align*}
\delta=\norm{I-DM}_\infty
 &\le \frac{1\,653\,844\,957\,136\,734\,171\,108}{2^{100}}<1,\\
\norm{D}_\infty&<4046,\quad \norm{Mv-b}_\infty<1.331\cdot 10^{-13},\\
\min v_j&>0.000404084 .
\end{align*}
Here matrix norms are maximum row-sum norms. These are outward bounds, obtained by enclosing \(\sqrt3\) with consecutive integers bracketing \(2^{150}\sqrt3\), rounding entries of \(2^{50}M\) and \(2^{50}b\) outward, and bounding the resulting row sums using absolute values. For instance an entrywise error at most \(r\) in \(M\) adds at most \(327r\sum_k|D_{ik}|\) to row \(i\) of the defect. Since \(\delta<1\), \(M\) is invertible and \(\norm{\alpha-v}_\infty\le\norm{D}_\infty\norm{Mv-b}_\infty/(1-\delta)<5.39\cdot10^{-10}\). In particular every exact weight is strictly positive.

The map \(\Phi(A)=\sum_j\alpha_j K_jAK_j^*\) is now CP, covariant and trace preserving on the \emph{full} 64-dimensional input, not just its occupied subspace. Write \(\Omega=\Phi(\rho^{\otimes3})\). Every one-body marginal is the same real symmetric matrix \(x\); \(xw^*=0\) forces
\[
x_{i3}=(2x_{i1}+x_{i2})/\sq \quad (0\le i\le3).
\]
Consequently the five listed coordinates and \(\Tr x=1\) determine \(x\) completely. They are those of \(\eta_{1/2}\), establishing the claimed three-copy channel.

To convert it to a single-input operation put two four-level memory slots in each of three invariant flag sectors and take
\[
\tau=\tfrac13\big(\Omega^{(2)}\oplus(\rho\otimes\eta_{1/2})\oplus\rho^{\otimes2}\big),
\qquad H_C=H^{(2)}\oplus H^{(2)}\oplus H^{(2)} ,
\]
where \(\Omega^{(2)}=\Tr_1\Omega\), \emph{not} an assumed product. Dephase the flag. In flag 0 emit the first stored slot and store the new input followed by the other slot in flag 1. In flag 1 emit the second stored slot and store the new input and the first slot in flag 2. In flag 2 apply \(\Phi\) to all three sources, emit one output and store the other two in flag 0. The permutations preserve energy. After averaging over the flags the emitted marginal is \(\eta_{1/2}\); the three catalyst blocks, with their probabilities, are exactly restored. Dephasing of the invariant flags makes this channel covariant on arbitrary inputs. Its 329 Kraus terms are the two flagged permutations and the 327 flagged matrices. Figure~\ref{f:cycle} follows the two memory slots through the flag sectors.
\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/flag-cycle.pdf}
\caption{One use of the returned catalyst at \(q=1/2\). Each box gives the two-slot memory state conditioned on the initial flag. One step advances the flag, takes a fresh \(\rho\), and emits one marginal \(\eta_{1/2}\). The three sectors each have probability \(1/3\), so the cyclic shift restores the whole memory marginal. The first block is a two-body marginal of \(\Omega=\Phi(\rho^{\otimes3})\), not a product assumption.}\label{f:cycle}
\end{figure}

For the smaller construction the two-copy certificate tabulates 35 positive algebraic weights \(a_j\) and sparse real matrices \(L_j\) of definite shift over \(\mathbb Q(\sq)\). In these data each weight is explicit, not implicit. Let \(S\) swap the two slots. The tested identities are
\[
\sum a_j L_j^*L_j=I_{16},\qquad
Z_0=\sum a_j L_j\rho^{\otimes2}L_j^*,\qquad
\tfrac12(\Tr_1 Z_0+\Tr_2 Z_0)=\eta_{2/5}.
\]
The data also satisfy \((w\otimes I)L_jR_0^{\otimes2}=(I\otimes w)L_jR_0^{\otimes2}=0\). Thus averaging the channel with its output swap gives a covariant two-copy channel with the two prescribed marginals. The same flag cycle uses \(\tau=(\eta_{2/5}\oplus\rho)/2\): in the first sector emit the stored state and store \(\rho\) in the second, and in the second use the two-copy channel and store one output in the first. The eight-dimensional catalyst has rank five. The smaller program in Theorem~\ref{th:ceiling} is consumed, not returned.
\end{proof}

For example \(\Tr[(Z/5)\eta_{1/2}]=11/4<14/5\). Hence even allowing consumption, a measured program cannot reproduce the coherent construction. The comparison concerns a channel class, not entanglement remaining in the system and catalyst. Also \(D(\eta_{1/2},\sigma)=(1+\sqrt5)/8\): the attained marginal is still far from the ideal plane state. To see the distance, \(g\) has equal squared projections \(1/2\) inside and outside \(\ran W\); diagonalizing \(g-\sigma\) gives eigenvalues \((1\pm\sqrt5)/4,-1/2,0\).

\section{Weighted angles without a restriction on access}\label{s:weight}
We now allow arbitrary coherent covariant channels; the measured-program reduction need no longer hold. It suffices instead that the output helper support not expand. More precisely, take \(n\ge1\) independent copies of \(\rho\) and an independent helper \(\tau\). Put \(R=\supp\rho\) and \(F=\supp\tau\), the actual occupied input subspaces. A deterministic covariant channel gives a joint output with \(m\ge1\) marginals supported in the designated subspaces \(Q_j\) and with the helper marginal supported in \(F\) for the same helper generator. Inclusion is meant literally, not equality of rank or spectrum. Support nonexpansion alone does not guarantee a reusable catalyst.

For an isometry \(V_R\) onto \(R\), write \(H\) for the generator on its ambient space and define
\begin{align}
 A_R(w)&=V_R^*e^{wH}V_R,\quad G_R(a)=A_R(a)>0\quad(a\in\R),\notag\\
 \Gamma_R(a,b;t)&=\big\|G_R(a)^{-1/2}A_R((a+b)/2-it)G_R(b)^{-1/2}\big\|\op .\label{eq:gamma}
\end{align}
It is the largest overlap between unit vectors in \(R_a=e^{aH/2}R\) and \(e^{-itH}R_b\), hence independent of the support basis and of the energy origin. The weights are mathematical probes, not physical filters applied to a catalyst.

\begin{theorem}[Finite-block weighted support inequality]\label{th:angle}
For arbitrary finite real generator spectra, all protocols as above obey
\begin{equation}\label{eq:angleineq}
\Gamma_R(a,b;t)^n\le\prod_{j=1}^m\Gamma_{Q_j}(a,b;t)\qquad(a,b,t\in\R).
\end{equation}
All exact correlated-catalytic protocols obey this constraint.
\end{theorem}
\begin{proof}
Choose Kraus operators of definite shift from the covariant Choi decomposition. Label the Stinespring environment by those operators with the opposite shifts as energies. Its isometry \(J\) then intertwines the full generators. The joint output support is contained in the product of the marginal supports: the expectation of each orthogonal marginal-complement projector vanishes in a positive state. The product input is faithful on \(R^{\otimes n}\otimes F\), hence
\[
J(R^{\otimes n}\otimes F)\subseteq \bigotimes_jQ_j\otimes F\otimes E.
\]
Indeed \(\Tr(PJxJ^*)=0\) implies \(PJ\sqrt{x}=0\) for the forbidden projector \(P\). Intertwining extends to all matrix exponentials, so for \emph{each} \(a\), \(J\) maps \(R_a^{\otimes n}\otimes F_a\) inside \((\bigotimes_j Q_{j,a})\otimes F_a\otimes E\); weighting the entire environment does not change its subspace. It also intertwines real translations. Isometries preserve overlap, enlargement can only increase it, and maximum overlap is multiplicative on tensor products since operator norms multiply. Comparing \(a\) with the translated \(b\) yields \eqref{eq:angleineq} with \(\Gamma_F(a,b;t)\) as a factor on both sides. For fixed \(a,b\), one diagonal entry of \(A_F((a+b)/2-it)\) is entire in \(t\) and nonzero at zero by positivity. Thus the factor is nonzero on a dense set. Cancel there, and pass to the remaining times by continuity.
\end{proof}

\paragraph{What it contains.}
At zero weights this is the maximal support fidelity of Duan, Feng and Ying~\cite{dfy}, evaluated along a group orbit; neither maximal fidelity nor analytic catalytic cancellation~\cite{ms} is itself new. For a compact connected group the unweighted comparison holds elementwise by covariant dilation and dense nonvanishing of the helper's real-analytic matrix coefficient. More generally it holds on the identity component. For \eqref{eq:rw} the parity \(e^{-i\pi H}=\diag(1,1,-1,-1)\) compresses to \((3/5)I\) on \(\ran R_0\) and to zero on \(\ran W\). Thus no finite source block with support-nonexpanding helper produces even one ideal target. Locally, the second-order expansion gives \(c_R(t)=1-\lambda_{\min}(V_R^*H(I-P_R)HV_R)t^2/2+O(|t|^3)\), where \(c_R(t)=\Gamma_R(0,0;t)\); this follows by expanding \(A_R(-it)^*A_R(-it)\). Writing \(\mu_R\) for this minimum eigenvalue gives \(n\mu_R\ge\sum_j\mu_{Q_j}\) by comparing quadratic terms; for a pure ray, \(\mu\) is its energy variance. In the plane \(\ran W\), the vector \(W(-1/\sq,1)^T\) has its image under \(H\) still in the plane, so \(\mu_{\ran W}=0\). No finite number of copies of \(\sigma\) can therefore yield even one exactly pure asymmetric clock marginal in this model. Local leakage alone does not detect the earlier parity obstruction from \(\rho\) to \(\sigma\).

Let \(\nu_R(w)\) be the minimum order of vanishing of the entries of \(A_R\) at \(w\), with identically zero entries ignored. At \(w=a-it_0\), \(\Gamma_R(a,a;t)\) is comparable to \(|t-t_0|^{\nu_R(w)}\) near \(t_0\), since its leading matrix coefficient is nonzero and the two fixed Gram factors are invertible. Hence \eqref{eq:angleineq} implies \(n\nu_R(w)\ge\sum_j\nu_{Q_j}(w)\). For integer system charges this is a divisibility constraint on the entrywise Laurent polynomial gcd in \(x=e^w\), up to monomials. It is not a test of determinant zeros. Neither this family of common zeros nor the unweighted profile suffices, even when combined.

\begin{theorem}[A zero-free mixed obstruction]\label{th:zero}
There are rank-two mixed states in dimensions four and six with the following properties. Each support compression has entrywise gcd one, every unweighted \(n\)-to-one support comparison passes, and the source possesses every target frequency. Yet no positive finite block of sources yields even one exact target marginal with a finite support-nonexpanding helper.
\end{theorem}
\begin{proof}
Use \(p=4/5,\ s=1/3,\ c=\sqrt{1-s^2}\), and put
\[
 B=\begin{pmatrix}c&-s\\s&c\end{pmatrix},\quad V_R=\binom{\sqrt p\,I}{\sqrt{1-p}\,B},
 \quad H_S=\diag(0,2,1,3),\qquad x_R=V_R\diag(3/5,2/5)V_R^* .
\]
The unequal positive eigenvalues ensure a nonzero gap-two coherence between the energy-one and energy-three levels, in addition to gaps one and three. On the target let \(X,Z\) be the Pauli matrices and set
\[
 C_1=0.009(I+X/2),\quad C_2=0.001(I+Z/2),\quad C_0=I-C_1-C_2 .
\]
These decimals are exact, and the matrices are positive definite. With their positive square roots set
\[
 V_Q=\begin{pmatrix}\sqrt{C_0}\\ \sqrt{C_1}\\ \sqrt{C_2}\end{pmatrix},
 \qquad x_Q=V_QV_Q^*/2,\qquad H_T=\diag(0,0,1,1,2,2).
\] In the variable \(x=e^w\) the two compressions are
\begin{align*}
 A_R&=\tfrac1{45}\begin{pmatrix}36+8x+x^3&2\sqrt2(x^3-x)\\2\sqrt2(x^3-x)&x+36x^2+8x^3\end{pmatrix},\\
 A_Q&=\tfrac1{2000}\begin{pmatrix}1979+18x+3x^2&9(x-1)\\9(x-1)&1981+18x+x^2\end{pmatrix}.
\end{align*}
At the possible off-diagonal roots \(0,\pm1\) for the source, its first diagonal does not vanish. For the target the only possible root is 1, where the compression is \(I\). Neither has a common zero. In particular the target cannot itself yield a pure asymmetric finite circle state under an ordinary covariant channel: the nonconstant characteristic Laurent polynomial of such a ray (up to shifting integer charges) would divide every entry of the target compression by the factorization explained below. No nontrivial symmetry-invariant flag accounts for the example: a projection commuting with \(H_S\) is diagonal and the connected off-diagonal graph of \(P_R\) forces it to be scalar if it reduces \(R\). A projection commuting with \(H_T,P_Q\) has energy blocks \(D_j\) satisfying \(D_j\sqrt{C_j}=\sqrt{C_j}D\) for one projection \(D\) on the code plane. Hermiticity implies \([D,C_j]=0\); the \(X,Z\) coefficients force it scalar, and each \(C_j\) is invertible.

For \(|x|=1,\ x=e^{-it}\), put \(D=\diag(1,x^2)\), \(J=xD^*B^*DB\). Then \(A_R=D[pI+(1-p)J]\). As \(\norm{D^*B^*DB-I}\op=2s|\sin t|\), the least singular value of \(I-J\) is at least \(2(1-2s)|\sin(t/2)|\). Indeed \(s_{\min}(I-J)\ge|1-x|-\|J-xI\|\op\) and \(|\sin t|\le2|\sin(t/2)|\). Now \([pI+(1-p)J]^*[pI+(1-p)J]=I-p(1-p)(I-J)^*(I-J)\), giving
\[
 c_R(t)^2\le 1-4\kappa_R\sin^2(t/2),\qquad
 \kappa_R=p(1-p)(1-2s)^2=4/225.
\]
For the target \(\norm{A_Q}\op\ge|\Tr A_Q|/2=|\sum_{j=0}^2 a_jx^j|\) with \((a_0,a_1,a_2)=(0.99,0.009,0.001)\). Squaring and using \(\sin^2t\le4\sin^2(t/2)\) gives
\[
c_Q(t)^2\ge 1-4(a_0a_1+a_1a_2+4a_0a_2)\sin^2(t/2).
\]
The coefficient in parentheses is \(12879/10^6<4/225\). Thus \(c_R^n\le c_Q\) at every time for every \(n\ge1\).

Finally take equal weights \(a=b=\log r\) at parity. The first source column has even energy zero and odd energies one and three. Its normalized weighted parity expectation gives
\[
\Gamma_R(\log r,\log r;\pi)\ge 1-\frac{2p}{p+(1-p)c^2r+(1-p)s^2r^3}
\ge 1-\frac{72}{r^3}.
\]
The corresponding target matrix is \(I-2D_r\), \(D_r=rG^{-1/2}C_1G^{-1/2}\), \(G=C_0+rC_1+r^2C_2\). For \(r\ge1\), \(r^2I/2000\le G\le r^2I\) and \((9/2000)I\le C_1\le(27/2000)I\). Therefore
\[
9/(2000r)\, I\le D_r\le (27/r)I .
\]
For \(r\ge54\) the norm of \(I-2D_r\) is at most \(1-9/(1000r)\). For each finite \(n\) take \(r=100\sqrt n\). Bernoulli's inequality shows that the source's \(n\)-fold overlap exceeds the target overlap by at least \(9/(500\,000\sqrt n)>0\), contradicting Theorem~\ref{th:angle}. The weight changes with \(n\), and is finite for each witness. Figure~\ref{f:defects} compares the bounds before and after weighting.
\end{proof}
\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/weighted-defects.pdf}
\caption{Why weighting changes the comparison for the zero-free pair of Theorem~\ref{th:zero}. Lines are proof bounds, not computed overlap profiles. (a) The source defect is at least \(4(4/225)u\), the target defect at most \(4(12879/10^6)u\). Thus \(c_R(t)^n\le c_Q(t)\) for every finite \(n\ge1\). (b) At equal weights \(\log r\) and parity, the defect \(1-\Gamma_R^n\) is at most \(72n/r^3\); \(1-\Gamma_Q\) is at least \(9/(1000r)\) for \(r\ge54\). At \(r=1000\) for \(n=100\), the source upper bound (dot, \(4/5\)) lies below the target lower bound (open square, \(1\)) in these units, ruling out conversion. The proof takes \(r=100\sqrt n\) for general \(n\).}\label{f:defects}
\end{figure}
The proof survives strict perturbations within this graph and coefficient family: positivity of the target blocks gives an upper bound \(1-2\lambda_{\min}(C_1)/r\) at large \(r\), whereas the source lower bound is \(1-O(r^{-3})\). Strict inequality of the unweighted coefficients persists. This is stability in a fixed-rank parameterization, not stability under rank opening.

There is also a rank-constrained trace-distance estimate. At \(r=100\sqrt n\), let \(\omega\) be attainable on the six-level target with rank two and set \(d=\norm{P_\omega-P_Q}\op\). Since \(x_Q=P_Q/2\), multiplying \(\omega-x_Q\) on the left by \(I-P_\omega\) shows \(D(\omega,x_Q)\ge d/2\) (equal ranks give \(\|(I-P_\omega)P_Q\|\op=d\), and traceless Hermitian differences have operator norm at most half their trace norm). The weighted support distance is at most \(rd\): for any unit \(y\) in one subspace, project \(y\) into the other before applying \(r^{H_T/2}\), whose condition number is \(r\), and take both directed gaps. Changing a projection in \(PUP\) changes its norm by at most twice the projector distance. Thus \(2rd\ge 9/(500\,000\sqrt n)\), proving \(D(\omega,x_Q)\ge9/(200\,000\,000\,n)\). Rank one has distance at least \(1/2\) by testing its support. In contrast, when a subspace has dimension above half the ambient dimension, any two weighted and rotated copies intersect, so their maximum overlap is always one. This explains why a different method was necessary for the rank-three family.

\paragraph{An intermediate obstruction with a nonphysical zero.}
For comparison retain the support \(R\) from Theorem~\ref{th:zero}, now with its uniform density. Let \(h(x)=0.99+0.01x,\ e=0.001,\ d=0.0003\) and set
\[
B_0=(1+e)I-d(X+Z),\quad B_1=-2eI+dX,\quad B_2=eI+dZ .
\]
Define \(M_j\) as the four coefficients of \(h(x)(B_0+xB_1+x^2B_2)\). In the \(I,X,Z\) basis the coefficient triples are
\[
\begin{array}{r|rrr}
0&0.99099&-0.000297&-0.000297\\
1&0.00803&0.000294&-0.000003\\
2&0.00097&0.000003&0.000297\\
3&0.00001&0&0.000003
\end{array}
\]
so each \(M_j\) is positive definite and they sum to \(I\). Stack their square roots at energies \(j=0,1,2,3\) to obtain the target support isometry as before. Its compression has common factor \(x+99\), and no further one since \(B(x)\) has off-diagonal \(d(x-1)\) and \(B(1)=I\). The source compression has gcd one. Thus the zero-order inequality forbids every finite source block. Nevertheless with \(u=\sin^2(t/2)\) the target squared norm is at least the squared half trace
\[
|h(e^{-it})|^2|1+e(1-e^{-it})^2|^2\ge1-4(0.0099+2e)u.
\]
The unweighted comparisons all pass since \(0.0119<4/225\). The obstruction is different from the extraction of a single pure asymmetric factor from the target. Such an extraction by an ordinary covariant channel to a finite circle representation would force the dilated input plane into \(\ket\psi\otimes E\), since the output marginal is pure. The restricted dilation is therefore \(\ket\psi\otimes L\) for an isometry \(L\). Intertwining gives \(A_Q(x)=\langle\psi,x^{H_o}\psi\rangle L^*x^{H_E}L\). After shifting energy origins these are Laurent polynomials in integer charges. The matrix coefficient at each environmental charge is positive semidefinite. Up to a monomial the only possible nonconstant factor for integer charges is \(h\); its quotient has a negative coefficient matrix \(B_1\), impossible for a compression of spectral projections. This last argument uses the characteristic-function framework of~\cite{ms}.

\section{What a finite memory can hide under rank opening}\label{s:memory}
Return to \eqref{eq:rw}. The unweighted parity gap also supplies
\(D(\omega,\sigma)\ge(3/5)^n/4\) for attainable outputs of rank at most two from \(n\) sources: the support-angle gap is at most \(2\norm{P_\omega-P_\sigma}\op\) at equal ranks and \(D\ge\norm{P_\omega-P_\sigma}\op/2\). For rank one test its support. This argument no longer controls rank-three or full-rank outputs. We give an all-rank bound for one input with exactly returned helper by paying explicitly for memory size.

\begin{prop}\label{pr:memory}
Let \(P=P_\sigma,\ f_x(t)=\norm{\sqrt x\,e^{-itH}\sqrt x}_1\), \(c(t)=\norm{P e^{-itH}P}\op\). Suppose \(f_\rho(t)\ge a>b\ge c(t)\) on \([(1-1/L)t_*,t_*]\), \(L\ge2\) an integer, \(t_*>0\). A one-input coherent covariant protocol with exactly returned \(\tau\) occupying \(s\) distinct energies and output \(\omega\) satisfies, for every positive integer \(k\),
\[
D(\omega,\sigma)\ge\ell:=\Tr[(I-P)\omega]\ge
\frac{[a^k/T_{s,L}-b^k]_+^2}{4k},\qquad
T_{s,L}=\sum_{j=0}^{s-1}2^j \binom{L(s-1)}{j}.
\]
There is no condition on the energy spacings or the least occupied population.
\end{prop}
\begin{proof}
Reuse the channel \(k\) times on fresh independent inputs. Exact return and linearity of the next local operation imply that every emitted marginal is \(\omega\), even if the outputs are correlated. Covariance and root-fidelity data processing after tracing out the memory give \(f_\rho(t)^k f_\tau(t)\le f_v(t)\) for the joint emitted state \(v\). The commuting projection union bound gives \(e_v=\Tr[(I-P^{\otimes k})v]\le k\ell\). For any projector \(Q\), unitary \(U\), and state \(v\), splitting \(U=QUQ+(I-Q)U+QU(I-Q)\) and applying the Hilbert--Schmidt Cauchy--Schwarz bound for trace norms gives
\[
\norm{\sqrt v U\sqrt v}_1\le (1-e_v)\norm{QUQ}\op+\sqrt{e_v}+\sqrt{e_v(1-e_v)}
\le\norm{QUQ}\op+2\sqrt{e_v}
\]
with \(e_v=\Tr[(I-Q)v]\). Thus \(f_\rho^k f_\tau\le c^k+2\sqrt{k\ell}\).

It remains to find a time in the interval where \(f_\tau\) is not too small. Write \(\phi(t)=\Tr(\tau e^{-itH_C})=\sum_{\alpha=1}^s p_\alpha e^{-itE_\alpha}\), so \(f_\tau\ge|\phi|\). For \(s=1\) this modulus is one. Otherwise take \(N=L(s-1)\), \(h=t_*/N\), \(z_\alpha=e^{iE_\alpha h}\). Newton interpolation of \(z^N\) at the \(s\) nodes gives a polynomial \(r(z)=\sum_{j=0}^{s-1}r_jz^j\) with these values and \(\sum|r_j|\le T_{s,L}\). Indeed its divided difference of order \(j\) is the complete homogeneous polynomial of degree \(N-j\) in \(j+1\) nodes, at most \(\binom{N}{j}\) in modulus, and each Newton product has coefficient sum at most \(2^j\). The polynomial identity continues to repeated nodes. Multiplying \(r(z_\alpha)=z_\alpha^N\) by \(p_\alpha z_\alpha^{-N}\) and summing gives \(1=\sum_j r_j\phi((N-j)h)\). All the sampled times lie in the indicated interval. This proves the asserted lower bound by using a sample with \(|\phi|\ge1/T_{s,L}\).
\end{proof}
For \eqref{eq:rw}, \(f_\rho(\pi)=3/5,\ c(\pi)=0\). Centering \(H\) at \(3I/2\) gives Lipschitz constants \(3/2\) for both quantities by the unitary difference bound and Schatten H\"older. Choose \(L=48,\ t_*=\pi,\ a=1/2,\ b=1/10\). With \(T=T_{s,48}\), taking the least positive \(k\) with \(5^k\ge2T\) gives the floor \(1/(16k4^kT^2)\). In particular the number \(s\) of \emph{occupied energies}, not the rank of \(\tau\), is \(\Omega(\log(1/D))\) as the error \(D\) tends to zero. To see the constants, for \(s\ge2\) successive terms read backwards in \(T\) have ratio at most \(1/94\). Hence \(T\le(94/93)(96e)^{s-1}\le300^{s-1}\). Using \(k=4s-3\) gives
\[
D(\omega,\sigma)\ge[64(4s-3)(23\,040\,000)^{s-1}]^{-1}.
\]
The constants are very small. It is a lower bound, with no matching cost construction. With one-use return error \(D(\omega_C,\tau)\le\delta\), the \(j\)-th emitted marginal is within \((j-1)\delta\) of \(\omega\) by contractivity and iteration of the induced catalyst channel. The same proof bounds \(D(\omega,\sigma)+(k-1)\delta/2\), not \(D(\omega,\sigma)\) alone. No unchanged-return assertion under source preparation noise follows.

For orientation, there is no uniform all-rank floor independent of the helper: \(\sigma_\epsilon=(1-\epsilon)\sigma+\epsilon I_4/4\) is an allowed full-rank target in~\cite{parent}, and \(D(\sigma_\epsilon,\sigma)=\epsilon/2\). Nor can one identify the finite exact problem with the usual approximate independent-copy problem. For the uniform plane states \eqref{eq:rw}, the within-support contribution to the metric-adjusted quantum geometric tensor vanishes, and the scalar tensor in the convention of~\cite{yt} reduces to \(\Tr[xH(I-P_x)H]\). The two numbers are \(16/25\) and \(1/2\), respectively. The stabilizers are trivial in the circle, so the approximate i.i.d.\ rate theorem of~\cite[Thm.~1]{yt} gives \(32/25\), notwithstanding the exact parity obstruction. It also gives rate \(2\) from \(\sigma\) to \((\ket0+\ket1)/\sqrt2\) at charges \(0,1\), whose scalar tensor is its variance \(1/4\), despite the zero finite exact yield above. Both rates are applications of the cited theorem with global vanishing trace-distance error, not new asymptotic laws.

\section{Counting exact marginals with a polynomial filtration}\label{s:degree}
The preceding weighted angles are blind to the common rank-three support of all interior \(\eta_q\). A density-weighted filtration detects differences on that same support. For integer charges write \(z^H=\diag(z^{h_j})\) in a charge eigenbasis. For nonzero \(R\) let \(\mathcal S_R=z^H R\) denote the span over \(\C(z)\). Define
\[
F_k(R)=\{v(1):v\in\C[z]^d\cap\mathcal S_R,\ \deg v\le k\},\quad
D_R=\sum_{k\ge0}(P_R-P_{F_k(R)}),\quad \A(x)=\Tr(xD_{\supp x}).
\]
Use actual orthogonal projectors, not degree labels assigned to an arbitrary nonorthogonal basis. A scalar energy shift leaves the rational subspace unchanged.

\begin{lemma}\label{le:fil}
The sum defining \(D_R\) terminates and \(D_{R\otimes Q}=D_R\otimes P_Q+P_R\otimes D_Q\). If a covariant channel sends a state \(x\) faithful on \(R\) to a state supported in \(Q\), then \(\Tr(\Lambda(x)D_Q)\le \A(x)\).
\end{lemma}
\begin{proof}
The polynomial module \(\C[z]^d\cap\mathcal S_R\) is saturated: cancel a nonzero scalar polynomial in the ambient rational subspace. Over the principal ideal domain \(\C[z]\) it is a direct summand, so a basis matrix has a polynomial left inverse and full rank at every finite point. Choose a column-reduced basis \(B(z)\) with independent highest-degree column coefficients~\cite{forney}. For completeness, a dependence among leading columns is removed by subtracting monomial multiples of other columns from one of largest degree in the dependence. This unimodular step decreases the sum of degrees and preserves the full finite-point rank. When it stops, degrees of combinations obey \(\deg(Ba)=\max_i(\deg B_i+\deg a_i)\) over nonzero coefficients. Consequently \(F_k(R)\) is the span of \(B_i(1)\) for columns of degree at most \(k\), and exhausts \(R\).

The tensor of two reduced bases is again a basis of the same kind: full finite-point rank and full leading-column rank both tensor, and the degrees add. Full finite-point rank excludes poles in the coefficient vector of any polynomial section, so the tensor basis indeed generates the full polynomial module. Thus \(F_k(R\otimes Q)=\sum_{i+j\le k}F_i(R)\otimes F_j(Q)\). On the tensor product of the orthogonal flag increments of indices \(i,j\), both sides of the claimed formula for \(D_{R\otimes Q}\) have value \(i+j\).

Each definite-frequency Kraus operator \(K\) sends \(R\) into \(Q\) by positivity. The identity \(Kz^{H_i}=z^{-\Delta}z^{H_o}K\) shows that a polynomial section \(v\) for \(R\) gives a polynomial section \(Kv\) for \(Q\) of no larger degree. Hence \(K F_k(R)\subset F_k(Q)\). Compress \(\sum K^*(P_Q-P_{F_k(Q)})K\) to \(R\); it is a positive contraction annihilating \(F_k(R)\). It is bounded above by \(P_R-P_{F_k(R)}\). Sum these inequalities and take the expectation in \(x\).
\end{proof}

\begin{cor}\label{co:deg}
With \(n\) independent source copies and a whole, exactly returned finite helper, exact target marginals \(x_j\) require \(\sum_j\A(x_j)\le n\A(\rho)\) for integer source and target charges. The helper may have an arbitrary finite real spectrum.
\end{cor}
\begin{proof}
For integer charges apply Lemma~\ref{le:fil} with the product of all output marginal supports as the ambient \(Q\). Tensor additivity leaves the sum of marginal expectations, and the equal helper expectations cancel. This is the additive/superadditive cancellation principle of~\cite[Props.~S.36--S.37]{st}. For arbitrary helper energies extend \(1\) to a rationally independent basis for the rational span of the system and helper energies. Clear denominators by \(L\) and regard the time flow as dense in the associated torus of integer-charge generators. Covariance extends to the torus, hence to its first circle. There the system charges are \(LH\); substituting \(z^L\) in a reduced basis preserves full pointwise and leading-column rank and multiplies all degrees by \(L\). Thus \(\A_{LH}=L\A_H\); divide by \(L\) after canceling the helper.
\end{proof}
Here \(F_0(R)=\bigcap_{z\ne0} z^HR\) is the largest invariant subspace inside \(R\), by the constant-section definition. Thus \(\A(x)>0\) exactly when \(\supp x\) is noninvariant. In particular a target with support noninvariant under the identity component of a compact Lie action has a finite bound on its exact marginal production rate: choose a circle acting nontrivially on the support. Such a circle exists by choosing a noncommuting generator in a maximal torus and perturbing it to a rational torus direction. No such deduction concerns a purely discrete failure of invariance.

For the planes \(\ran R_0,\ran W\) and \(T\) in \eqref{eq:rw}, respective reduced bases are
\[
\begin{pmatrix}1&0\\-\sq z^2&4z\\z&-\sq\\0&z^2\end{pmatrix},\
\begin{pmatrix}\sq/2&0\\-z^2/2&2\sq z/3\\z&-\sq/3\\0&z^2\end{pmatrix},\
\begin{pmatrix}1&0&0\\0&-z/2&\sq/2\\0&1&0\\0&0&z\end{pmatrix}.
\]
Multiplying by \(z^{-H}\) places each column in its specified constant subspace. Each matrix has a nonzero constant maximal minor and independent leading column vectors. The degrees are \((2,2),(2,2),(0,1,1)\), so
\[
\A(\rho)=\A(\sigma)=2,\qquad D_T=P_T-g,\qquad \A(\eta_q)=3q/4\quad(0<q<1).
\]
An exact conversion from \(n\) copies of \(\rho\) to \(m\) interior \(\eta_q\) marginals therefore requires \(m/n\le8/(3q)\); this does not prohibit one target as \(q\uparrow1\). At \(q=1\) the support drops and the interior formula does not apply: \(\A(\eta_1)=2\), not \(3/4\).

It is important not to attribute too much to this polynomial construction. Marvian~\cite[Eq.~234]{mar} introduced \(Q_H(x)=\Tr[xH(I-P_x)H]\) and established additivity and time-covariant monotonicity. For a joint state \(v\) with marginals \(a,b\), \(P_v\le P_a\otimes P_b\). Replacing \(I-P_v\) in its quadratic form by \(I-P_a\otimes P_b\) decreases it, and leakage under \(H_a+H_b\) from the product support splits into orthogonal \(P_a^\perp\otimes P_b\) and \(P_a\otimes P_b^\perp\) parts. The remaining expectation is \(Q(a)+Q(b)\). Thus correlated-catalytic cancellation already applies to this older quantity. Direct evaluation yields \(Q_H(\eta_q)=q/8\) for \(0<q<1\) (insert \(I-P_T=w^*w/8\)). It follows already from Marvian's quantity that for \(0<p,q<1\), \(n\) copies of \(\eta_p\) producing \(m\) exact \(\eta_q\) require \(mq\le np\), and one-copy conversion is possible precisely when \(q\le p\), by erasure. What differs for the degree construction is the \(\rho\)-input bound \(8/(3q)\), compared to \(128/(25q)\) from \(Q_H\); the ordering of the interior line is not a separate new conclusion.

\section{Discussion}
Exact support is the hypothesis connecting the two main theorems. For a measured reference it forces each frequency component of every active branch to send the occupied input space into the allowed output space, thereby restricting even interference between Kraus frequencies. For coherent access it makes a dilation carry an entire subspace into the product of the required output supports. Weighting that inclusion can detect an obstruction that no real-time unweighted overlap or common zero detects. Conversely, using a symmetric three-output construction rather than measuring a phase gives a rank-three marginal outside the measured-reference half-space.

These statements settle neither the optimal coherent parameter above \(1/2\) nor whether interior rank-three targets can approach \(\sigma\) with growing resources. A finite device at fixed accuracy, a sequence of ever larger devices, and an exactly correct device for the rank-two endpoint obey different restrictions here. No minimal catalyst dimension, physical realization by thermal operations, or necessity of final entanglement is asserted.

\appendix
\section{Independent seeds and restricted refiners}\label{a:refiner}
The coherent construction consumes fresh sources in a block. Could one maintain a stock of noisy target states by processing just one fresh source and one seed at a time? The restriction that no additional asymmetric helper is accessible changes this question.

\begin{prop}\label{pr:dual}
Suppose a covariant CPTP map with no extra asymmetric helper sends \(\rho\otimes\eta_p\), \(1/2\le p<1\), to two marginals \(\eta_{q_1},\eta_{q_2}\), without a product-output condition. Then
\[
(q_1+q_2)/2\le (1+7p)/10 .
\]
In particular at \(p=1/2\) the two equal outputs have \(q\le9/20\). The bound need not be optimal.
\end{prop}
\begin{proof}
Both marginal supports are in \(T\). For each frequency \(\Delta\), form the complex linear space of two-slot matrices \(K\) with that shift and \(K(\ran R_0\otimes T)\subset T\otimes T\). Equivalently impose
\(\binom{w\otimes I}{I\otimes w}K(R_0\otimes T_0)=0\), taking \(T_0\) to be any basis matrix of \(T\). Exact elimination gives dimensions \(1,2,3,8,11,11,11,6,1\) for \(\Delta=-6,-5,\ldots,2\), all others zero. The supplementary data include a basis and an independent rank check; no restriction is imposed by a trial subset of directions.

The supplied real matrices \(Y_0,Y_1,Z\) have dyadic denominator \(2^{30}\), with \(Y_i\) acting on the input and \(Z\) on one output. Write \(X(p)=\rho\otimes\eta_p,\ \bar Z=(Z\otimes I+I\otimes Z)/2,\ Y(p)=(2-2p)Y_0+(2p-1)Y_1\), and
\[
\gamma=-\Tr[Z(\sigma-g)]=538684349/2^{30}+617831155\sqrt3/2^{31}>0.
\]
For each of the nine frequency bases \(L_a\) and both endpoints \(p=1/2,1\), form the Hermitian matrix with entries
\(\Tr[Y(p)L_a^*L_b]+\Tr[\bar Z L_bX(p)L_a^*]\).
The exact data satisfy the following finite tests: all 108 elimination pivots across the 18 blocks are positive in \(\mathbb Q(\sq)\); and \(\Tr Y_0+Z_{00}<9\gamma/20,\ \Tr Y_1+Z_{00}<4\gamma/5\). The supplementary checker constructs these forms from the matrices and tests signs in the ordered real embedding, not with eigenvalue tolerances. Positivity extends to complex coefficients and to every intermediate \(p\) by affinity. Summing the forms on all Kraus operators and using full trace preservation gives
\[
0\le \Tr Y(p)+Z_{00}-\gamma(q_1+q_2)/2 .
\]
Interpolating the two costs proves the bound. The endpoint \(p=1\) is used only to interpolate forms on a fixed space: the physical input at that endpoint has smaller support and more available Kraus directions. Allowing extra asymmetric help would actually falsify the bound, since one can use the 48-dimensional catalyst and pass a half-strength seed untouched.
\end{proof}

There is also a fixed-block bound needing no dual certificate. With no extra asymmetric helper, send \(k\) independent sources and \(l\) independent seeds \(\eta_p\) to \(m\) exact \(\eta_q\) marginals. For \(p>0\), positivity gives \(\eta_p^{\otimes l}\ge p^l\sigma^{\otimes l}\), so the output dominates \(p^l v\) where \(v\) is the output on ideal seeds. Since \(\Tr[(I-P_\sigma)\eta_q]=(1-q)/2\), the union bound gives leakage of \(v\) outside \(P_\sigma^{\otimes m}\) at most \(m(1-q)/(2p^l)\). The projection argument of Proposition~\ref{pr:memory} and fidelity monotonicity on the ideal input then yield
\[
1-q\ge\frac{p^l}{2m}\big[f_\rho(t)^k f_\sigma(t)^l-c(t)^m\big]_+^2.
\]
For \(m>l\) there is a positive floor for each fixed block, uniformly for \(p\) bounded away from zero. At \(t=\pi-\delta\), \(f_\rho=3/5+O(\delta)\). The matrix \(W^*e^{-i\pi H}HW/2\) equals \(-\frac14\left(\begin{smallmatrix}3&\sqrt3\\\sqrt3&1\end{smallmatrix}\right)\) and has eigenvalues \(-1,0\). Therefore \(c=\delta+O(\delta^2)\), \(f_\sigma=\delta/2+O(\delta^2)\). For \(l>0\) the positive first term is order \(\delta^l\), the subtracted term order \(\delta^m\); for \(l=0\) take parity directly. This rules out bounded-size independent-seed strategies in this regime, not strategies with growing coherent memory or correlated initial seeds.

\section{Exact support versus near support}\label{a:controls}
\paragraph{Retuning without assuming any symmetry.}
Suppose a channel on source and helper outputs \(\sigma,\tau\) as its marginals on \(\rho\otimes\tau\). Replace \(\rho\) by any \(\xi\) of the same support. There is a possibly different helper state \(\nu\) with \(\supp\nu=\supp\tau\) such that the same channel on \(\xi\otimes\nu\) returns \(\nu\) and the new output has precisely \(\supp\sigma\). This is a change of helper state, not tolerance of source errors in one fixed experiment. Lai and Zhang's proof of support-stabilizer preservation~\cite[Prop.~S6]{lai} exploits this mechanism with the uniform input on the occupied space.

Here is a direct proof for general \(\xi\). Write \(F=\supp\tau\). There is no leakage from \(\supp\rho\otimes F\) into the complementary helper subspace by faithfulness of the designated input. The induced helper channels \(T_\rho,T_\xi\) restrict to \(F\), and
\(aT_\rho\le_{\rm CP}T_\xi\le_{\rm CP}bT_\rho\) for some \(b\ge a>0\), since \(a\rho\le\xi\le b\rho\). Thus a subspace invariant under every Kraus operator of either channel is invariant under the other: the positive probability of transition out of it is zero for both. Let \(V\) be a maximal stationary support of \(T_\xi\) on \(F\), obtained by convexly combining stationary states until no support can be added. It is invariant for \(T_\rho\). For its projection \(P_V\), \(T_\rho^*(P_V)\ge P_V\) on \(F\) by invariance and unitality. The positive excess has zero expectation in the faithful stationary state \(\tau\), hence is zero. This makes the complement invariant as well, for both channels. A nonzero complement would carry its own stationary state under \(T_\xi\) by Ces\`aro averaging, contradicting maximality. Therefore a faithful stationary \(\nu\) on \(F\) exists. The two product inputs now dominate one another up to positive constants. Positivity and partial trace preserve these bounds, proving equality of system output supports.

As an illustration of the invariant-support corollary in the introduction, take integer charges \((0,1,2)\) and
\[
\rho'=\begin{pmatrix}1/3&1/6&0\\1/6&1/3&0\\0&0&1/3\end{pmatrix},\quad
s_-=\begin{pmatrix}1/4&1/4&0\\1/4&1/4&0\\0&0&1/2\end{pmatrix},\quad
s_+=\begin{pmatrix}1/2&1/4&0\\1/4&1/2&0\\0&0&0\end{pmatrix}.
\]
Both rank-two targets and the faithful source have trivial state stabilizer. The first target's support is not invariant, whereas the second is a sum of energy eigenspaces. Thus both belong to the closure, but only \(s_+\) is reached exactly. These stabilizer deductions do not imply Theorem~\ref{th:zero}.

\paragraph{An explicit leaking sequence for a measured reference.}
Set
\[
 B_r=\tfrac12\begin{pmatrix}1&-\sq\\ \sq&1\end{pmatrix},\quad
 B_w=\tfrac12\begin{pmatrix}\sq&-1\\1&\sq\end{pmatrix},\quad
 V=\tfrac1{\sqrt{10}}\begin{pmatrix}3I&-B_r^T\\ B_w&3B_wB_r^T\end{pmatrix}.
\]
Block multiplication gives \(V^*V=I\) and \(VR_0=\sqrt{5/2}\,W\), so \(V\rho V^*=\sigma\). Program \(V\) with \(u_L\) and the phase POVM, without requiring support in \(T\). By the Fourier multiplier \(h_d^{(L)}\), for \(L\ge7\) the exact output is \(\omega_L=\sigma+C/L\), where
\[
C=\frac1{200}\begin{pmatrix}
60&6\sq&-21\sq&5\\
6\sq&24&-9&-25\sq\\
-21\sq&-9&-42&-9\sq\\
5&-25\sq&-9\sq&-42
\end{pmatrix}.
\]
Indeed one obtains \(C\) by summing \(-|\Delta-\Delta'|V_\Delta\rho V_{\Delta'}^*\) over the frequency components of \(V\). Thus \(\Tr C^2=7507/20000\) and \(D(\omega_L,\sigma)\le\norm{C}_F/L<5/(8L)\), but the leakage \(\Tr[(w^*w/8)\omega_L]=123/(800L)>0\). More strongly, with \(z=1/L\),
\[
\det(\sigma+zC)=9z^2(298453z^2-637550z+260625)/400\,000\,000>0
\]
for \(0<z\le1/7\). This explicit sequence of rank-four outputs is consistent with, and never violates, the exact rank-three ceiling.

\paragraph{Estimating and preparing the source also has a support cost.}
For any entanglement-breaking channel covariant under a connected compact Lie action, the output support is invariant for \emph{every} source, although the output density need not be invariant. Twirl a finite measure-and-prepare decomposition. Each active outcome weight is analytic and positive on a dense set, exactly as in Theorem~\ref{th:mo}. For a vector in the output kernel the nonnegative integrand must vanish at every group element for each active prepared state. Therefore the support is the span of whole group orbits of the active prepared supports. For \eqref{eq:rw} any invariant support of rank at most three omits an energy eigenvector, which \(\sigma\) occupies with probability \(1/4\). Such an output stays at least \(1/4\) from \(\sigma\). This does not apply to arbitrary coherent channels or to all measured-program processors on a retained quantum source.

\section*{Data and certificate availability}\label{data:certs}
The editable source bundle includes the complete finite certificates and check programs. The following directories are relative to \path{assets/}. Each named JSON file is in the directory's \path{certificate/} subfolder; each checker is in its \path{code/} subfolder unless indicated otherwise. The full SHA-256 checksums are in \path{assets/MANIFEST.sha256}; \path{assets/replay.sh} runs the checks without an optimization solver.
\begin{description}\small\raggedright
\item[Measured ceiling (Theorem~\ref{th:ceiling}).] In \path{measured/}: \path{EXACT_CLASSICAL_PROGRAM_CERTIFICATE.json} and \path{verify_dre10.py}.
\item[Coherent cycles (Theorem~\ref{th:cycle}).] In \path{three_copy/}: \path{THREE_COPY_EXACT_CERTIFICATE.json} and \path{verify_three_copy.py}; in \path{two_copy/}: \path{EXACT_CHANNEL_CERTIFICATE.json} and \path{verify_dre7.py}.
\item[Weighted example (Theorem~\ref{th:zero}).] \path{weighted/computations/verify_dre6.py} reconstructs the matrices and exact algebra from constants in the program. Finite evaluations illustrate, but do not prove, the all-block bound.
\item[Refiner dual (Proposition~\ref{pr:dual}).] In \path{refiner/}: \path{FRESH_EXACT_BASIS.json}, \path{FRESH_REFINER_DUAL.json} and \path{verify_refiner.py}.
\end{description}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. OpenAI Astra models assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High reviewed the mathematical presentation and layout. The results are presented with written proofs and finite computational certificates. No human proof verification or formalization is claimed.

\end{document}